\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dc}{d_{\rm c}}
\newcommand{\dd}{d_{\rm max}}
\newcommand{\iso}{\mathcal I}

\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Prob}{\mathbb P}

\newcommand{\I}{\mathbf 1}
\newcommand{\isolatedFamily}{\mathcal A}
\newcommand{\wh}{\widehat W}
\hypersetup{pdftitle={Integers without close divisors: the exact logarithmic exponent},pdfauthor={Giedrius Keraitis}}
\title{Integers without close divisors: the exact logarithmic exponent}
\author{Giedrius Keraitis\\ \small Independent researcher}
\date{26 December 2026\\[2pt]\small Version 1.0}
\begin{document}
\maketitle

\newcommand{\dif}{\,\mathrm d}
\begin{abstract}
Let $A(X;\delta)$ count the positive integers up to $X$ whose distinct divisors are separated by at least $\delta$ on the logarithmic scale. For every fixed $\delta>0$ we obtain
$A(X;\delta)\ll_\delta X(\log X)^{-\beta}$ with
$\beta=1-(1+\log\log3)/\log3$, and a matching lower bound in the logarithmic exponent. The main estimate controls overlap of signed sums by the probability of a resonance at the next selected prime and the exposure created for its successor. A finite rational certificate verifies the scalar inequality in this estimate. For a prescribed number of prime factors we prove a change of slope at density $1/\log3$. An explicit bound on the jump places the ordinary arithmetic model strictly inside an interval of constant conditional density.
\end{abstract}

\section{The exceptional set}
Call a positive integer $\delta$-isolated if $\log(v/u)\ge\delta$ for all divisors $u<v$. Write $A(X;\delta)$ for the number of such integers up to $X$, including 1. All logarithms are natural. Put

\[
 \dc=1/\log3,\quad t_*=\frac{\log\log3}{\log3},\quad
 \beta=1-\dc-t_*,\quad \theta=\frac{\log(11/10)}{\log3}>t_*.
\]
\begin{theorem}\label{headline}
For every fixed $\delta>0$,
\[
 A(X;\delta)\ll_\delta X(\log X)^{-\beta}\quad(X\ge2),\qquad
 A(X;\delta)=X(\log X)^{-\beta+o(1)}\quad(X\to\infty).
\]
\end{theorem}

Stef and Tenenbaum \cite[(1.5)--(1.6)]{st} use successive divisor ratios at least two. This is precisely $A(X;\log 2)$, up to the convention at 1, since the smallest ratio occurs for consecutive divisors. In Tenenbaum's survey \cite[(5),(8)]{survey}, the excluded integers are multiples of products $ab$ with $a<b<2a$. Indeed a close pair of divisors, divided by its gcd, gives coprime $a,b$ with $ab\mid n$, and the converse needs no coprimality. For the alternative convention forbidding equality as well, the count lies between $A(X;\log 2+\epsilon)$ and $A(X;\log 2)$ for every fixed $\epsilon>0$. Thus the logarithmic exponent agrees even though the sets differ.

Following Hall and Tenenbaum \cite{hall}, Stef \cite{stef} obtained the bounds reported in \cite{st,survey},
\[
 X(\log X)^{-\beta+o(1)}\ll A(X;\log2)\ll X\exp(-c\sqrt{\log\log X}).
\]

The upper estimate in Theorem~\ref{headline} matches the exponent of the displayed lower estimate. It does not determine an asymptotic equivalent or exclude smaller factors of order $(\log X)^{o(1)}$.

Maier and Tenenbaum \cite{mt} study the smallest logarithmic spacing for almost all integers. Ford, Green and Koukoulopoulos \cite{fgk} study clusters of divisors and equal subset sums. Below $k$ counts selected primes. We fix that count and ask for the exponential cost of avoiding every close pair under reciprocal-product weights. Neither a typical spacing estimate alone nor a bound for the maximum cluster size gives this conditional rate without further argument.

Hou and Zhao \cite{hz} use independent geometric prime exponents to represent harmonic weights. Mao and Song \cite{ms} use reciprocal sums in arithmetic reconstruction. We work directly with the radical and retain bounded factors throughout the comparison.

\paragraph{Structure of the proof.}
Section~\ref{bern} compares integer counts with independent prime selection. Sections~\ref{volume}--\ref{iteration} prove the critical exponential moment. Section~\ref{direct} completes Theorem~\ref{headline} independently of the later density results. Sections~\ref{fixed}--\ref{slope} establish the fixed-count rate and its change of slope. Sections~\ref{ordinary} and~\ref{plateau} deduce the arithmetic and conditional laws.

\section{Independent prime selection}\label{bern}
Suppress $\delta$ in $A(X;\delta)$ and write $\isolatedFamily$ for the family of isolated integers. Isolation passes to divisors.

Use a single family of independent indicators $\xi_p$ with $\Prob(\xi_p=1)=1/p$. Put

\[
 R_X=\prod_{p\le X}p^{\xi_p},\quad I_X=\{R_X\in\isolatedFamily\},\quad
 A(X)=\#(\isolatedFamily\cap[1,X]),\quad B(X)=\sum_{n\le X,\ n\in\isolatedFamily}1/n .
\]
\begin{prop}\label{compare}
There are absolute constants $C,c>0$ and $c_\delta>0$ such that for every $X\ge2$,
\[
 c_\delta\Prob(I_X)\le A(X)/X\le C\Prob(I_X),\qquad
 c\Prob(I_X)\le B(X)/\log X\le C\Prob(I_X).
\]
The harmonic comparison and the upper count bound hold for any nonempty divisor-closed family. The lower count bound uses an extension property proved below.
\end{prop}

\paragraph{Harmonic weights.}
Let $W(X)$ sum $1/\varphi(r)$ over squarefree $r\in\isolatedFamily$ with $r\le X$. In $\wh(X)$ replace this last constraint by requiring every prime factor to be at most $X$. Both sums include 1. Grouping by radicals gives $B(X)\le W(X)$, since the total reciprocal mass of integers with radical $r$ is $\prod_{p\mid r}(p-1)^{-1}$. Conversely, for squarefree $r$ we have $r/\varphi(r)=\sum_{d\mid r}1/\varphi(d)$. Writing $r=dm$ and retaining $m\in\isolatedFamily$ gives
\[
 W(X)\le\sum_{d\le X}\frac{\mu^2(d)}{d\varphi(d)}B(X/d)
 \le B(X)\prod_p\left(1+\frac1{p(p-1)}\right).
\]
The product converges absolutely.
\paragraph{Removing the size constraint.}
Write $C_X=\prod_{p\le X}(1-1/p)$ and $D_X=\{R_X\le X\}$. Each possible radical has probability $C_X/\varphi(r)$. Hence
\[
 \Prob(I_X)=C_X\wh(X),\qquad \Prob(I_X\cap D_X)=C_X W(X).
\]
Both events decrease coordinatewise. Harris's inequality gives
$\Prob(I_X\cap D_X)\ge\Prob(I_X)\Prob(D_X)$. Indeed, condition on the last bit and induct on the number of bits. The two conditional means decrease together, so their covariance is nonnegative. By grouping all integers by radical and applying Mertens' product theorem,
\[
 \Prob(D_X)=C_X\sum_{r\le X}\frac{\mu^2(r)}{\varphi(r)}
 \ge C_X\sum_{n\le X}\frac1n=e^{-\gamma}+o(1).
\]
Thus $W(X)\le\wh(X)\le(e^\gamma+o(1))W(X)$ and $B(X)\asymp(\log X)\Prob(I_X)$, with absolute constants for all $X\ge2$ by positivity on bounded ranges.

\paragraph{Upper count bound.}
For $n>\sqrt X$ use $\log n=\sum_{p^a\parallel n}a\log p$ and remove the entire prime power. The remaining divisor belongs to $\isolatedFamily$ for $n\in\isolatedFamily$. Dropping coprimality gives
\[
 A(X)\le\sqrt X+\frac2{\log X}\sum_{m\le X,\ m\in\isolatedFamily}
 \sum_{p^a\le X/m}a\log p
 \ll \sqrt X+\frac X{\log X}B(X)\ll X\Prob(I_X).
\]
Indeed $\sum_{p^a\le Y}a\log p\ll Y$ by Chebyshev's bound for $a=1$ and the estimate $O(\sqrt Y\log^2(2Y))$ for all higher powers together. Also $B(X)\ge1$ absorbs the first term.
\paragraph{Lower count bound.}
For sufficiently large $X$ depending on $\delta$, take $m\in\isolatedFamily$, $m\le X^{1/3}$ and a prime $X/(2m)<q\le X/m$. Since $X>8e^{3\delta}$, we have $q>e^\delta m$. The divisors of $mq$ form two copies of the divisors of $m$, one scaled by $q$. Every ratio across the copies is at least $q/m>e^\delta$. Hence $mq\in\isolatedFamily$, and its largest prime factor uniquely recovers $q$.

The prime number theorem gives $\gg X/(m\log X)$ choices uniformly since $X/m\ge X^{2/3}$. In the common coupling $R_{X^{1/3}}\mid R_X$, so $I_X\subseteq I_{X^{1/3}}$. Consequently
\[
 A(X)\gg\frac X{\log X}B(X^{1/3})
 \asymp \frac X3\Prob(I_{X^{1/3}})\ge\frac X3\Prob(I_X).
\]
For the remaining bounded range use $A(X)\ge1$ and $\Prob(I_X)\le1$, decreasing $c_\delta$ if necessary. This proves the proposition. \hfill$\square$

\paragraph{Exact one-prime recursion.}
Let $R_{p-}=\prod_{q<p}q^{\xi_q}$ over primes $q$, and define
\[
 b_p=\Prob(pR_{p-}\notin\isolatedFamily\mid R_{p-}\in\isolatedFamily).
\]
The conditioning event has positive probability. Independence of $\xi_p$ and heredity give $\Prob(I_p)=\Prob(R_{p-}\in\isolatedFamily)(1-b_p/p)$. Therefore
\[
 \Prob(I_X)=\prod_{p\le X}(1-b_p/p),\qquad
 \log\frac{X}{A(X)}=\sum_{p\le X}\frac{b_p}{p}+O_\delta(1).
\]
The logarithmic expansion has bounded total error since $0\le b_p\le1$ and $\sum_p p^{-2}<\infty$. Conditional on a surviving past, failure upon adding $p$ means exactly that $\log p$ lies within distance strictly less than $\delta$ of some $\log(u/v)$ with $u,v\mid R_{p-}$.

In particular, Theorem~\ref{headline} will yield
\begin{equation}\label{hazard}
 \beta=\lim_{X\to\infty}\frac{1}{\log\log X}\sum_{p\le X}\frac{b_p}{p}.
\end{equation}
This representation concerns the conditional effect of inserting a prime, averaged with harmonic weights.

\section{The critical exponential moment}\label{volume}
For Sections~\ref{volume}--\ref{direct} abbreviate $a=\log3$ and $d=\dc=1/a$. In this part $\PP_z$ denotes independent selection with probabilities $z/(p-1+z)$. The case $z=1$ is Section~\ref{bern}. Write $K_X$ for the number of selected primes through $X$. We work at $z=d$ to prove the following estimate.

Let $h=\delta/4$. For a finite list of selected log primes let $A$ be the union of closed intervals of radius $h$ about all their sums with coefficients in $\{-1,0,1\}$. Write $V=|A|$ for length. Thus $A$ is symmetric, contains $[-h,h]$, and starts as this interval. Let $V_X$ be its length at cutoff $X$. Set
\[
 T_X=K_X a-\log(V_X/(2h)).
\]
Adding a log prime $y$ gives $A'=A\cup(A+y)\cup(A-y)$, so the increment $\ell=\log(3V/|A'|)$ lies in $[0,a]$. Isolation means that every nontrivial signed sum has magnitude at least $\delta$, by taking differences of divisor logarithms.
\begin{theorem}\label{moment}
Uniformly in $X\ge2$, $\E_d[\I_{I_X}e^{\theta T_X}]\ll_\delta1$.
\end{theorem}

\subsection{The next selected prime}
Start after all primes of log height at most $x$ have been revealed. Here $x$ is deterministic or the log of a selected prime at a stopping time. Given the past, let $Y>x$ be the next selected log prime and put $U=x/Y$. Such a prime exists almost surely by divergence of the reciprocal prime sum and independence.

For clarity, the classical prime number theorem with remainder \cite{mv} gives
$\pi(v)=\operatorname{Li}(v)+E(v)$ with $E(v)\ll v\exp(-c\sqrt{\log v})$ for some $c>0$. Partial summation gives
\begin{equation}\label{pnt}
 \sum_{p\le e^x}\frac1p=\log x+C+O(x^{-3}).
\end{equation}
Indeed, after absorbing a constant, the remainder is bounded by
$|E(e^x)|e^{-x}+\int_{e^x}^{\infty}|E(v)|v^{-2}\dif v
\ll (1+\sqrt x)e^{-c\sqrt x}$. Also
$\log(1+d/(p-1))=d/p+O(p^{-2})$, and the tail of the latter error is $O(e^{-x})$. Thus uniformly for $y\ge x$ we have

\[
 \PP_d(Y>y)=\prod_{x<\log p\le y}(1+d/(p-1))^{-1}
 =(x/y)^d(1+O(x^{-3})).
\]

On each event fixing the stopping prime and the revealed configuration, all later indicators retain their original independent laws. The product estimate depends only on the starting height, so its constant is uniform over these histories. A possible atom at a specified log height at least $x$ costs at most $O(e^{-x})$, since selection of the corresponding prime is necessary. Thus the distribution function of $U$ differs from $u^d$ on $[0,1]$ by $O(x^{-3})$ uniformly.

Denote by $\E_0$ integration against the continuous comparison law of $U$ with density $d\cdot u^{d-1}$ on $(0,1)$. Write $\E$ for actual conditional expectation. For every bounded function $f$ of bounded variation,

\begin{equation}\label{bv}
 |(\E-\E_0)f(U)|\ll x^{-3}\operatorname{Var}_{[0,1]} f .
\end{equation}
This follows by decomposing into monotone functions and integrating the distribution functions. The comparison density of $Y$ is $d x^d/y^{1+d}$ for $y>x$.

Normalize the positive half of the old set by writing
\[
 S=\{s>0:xs\in A\},\quad m=|S|=V/(2x),\quad
 W=\int_S(s-1)_+^2\dif s,\qquad
 F=\int_S d\,\I_{\{s>1\}}s^{-1-d}\dif s.
\]
Thus $0\le F\le1$. All primed quantities use $A'$ and scale $Y$. Let $G$ denote survival after the next selection, always conditional on a surviving past. For $Y\in A$ failure is certain, since an old signed sum is within $h$ of $Y$. The new coefficient is nonzero. There are at most $V/(2h)$ components of $A$, whence
\begin{equation}\label{kill}
 \PP_d(G^c\mid\text{past})\ge F-O_\delta(m/x^2).
\end{equation}
Here and below the estimates are uniform over all surviving histories. To see the error, apply \eqref{bv} to the indicator of the old union in the new variable $U$.

\section{Paying for overlap over two selections}
Define
\[
 b=0.035,\qquad c=0.40,\qquad P=1-cF+bW\ge 1-c.
\]
The term $F$ measures immediate exposure to failure. A new point creates exposure for its successor because $A'$ contains $Y+(A\cap(0,\infty))$.
\begin{lemma}\label{drift}
For all sufficiently large $x$ depending only on $\delta$,
\[
 \E[\I_G e^{\theta\ell}P']\le P-0.0004m,\qquad
 \E[e^{\theta\ell}-1]\le 0.0912m.
\]
\end{lemma}
\begin{proof}
Put $q(y)=|A\cap(A+y)|$. Inclusion-exclusion bounds $3V-|A'|$ by $2q(Y)+q(2Y)$. For $v=1-|A'|/(3V)\in[0,2/3]$, the chord of $(1-v)^{-\theta}$ gives
\[
 e^{\theta\ell}-1\le \frac{3^\theta-1}{2V}(2q(Y)+q(2Y)).
\]
The comparison expectation of the bracket equals the integral of $q(r)$ over $r>x$ against
\[
 \frac d x (x/r)^{1+d}\big(2+2^d\I_{\{r>2x\}}\big)\le 2d/x.
\]
The bound follows separately on the two sides of $2x$. Since $\int_0^\infty q(r)\dif r=V^2/2$, the comparison bound on expected excess is $(3^\theta-1)dm$. For the discrete error, $q$ is a sum of at most $(V/(2h))^2$ trapezoids from pairs of components. More precisely, the variation of each is at most twice the length of its first component. Summing gives $\operatorname{Var}q\le V^2/h$. Applying \eqref{bv} after monotone substitution yields
\begin{equation}\label{excess}
 \E[e^{\theta\ell}-1]\le 0.1dm+O_\delta(m/x^2).
\end{equation}

For $u=x/Y$ set $G_0(u)=\int_S d\cdot u(1+su)^{-1-d}\dif s$. The translated positive half gives $1\ge F'\ge G_0(u)$. Even if the selection fails,
\[
 \I_{G^c}+c\I_G F'\ge (1-c)\I_{G^c}+cG_0(u).
\]
The integrand of $G_0$ is unimodal in $u$ with uniformly bounded variation. Thus
\begin{equation}\label{future}
 \E G_0(U)\ge d^2\int_S g(s)\dif s-O(m/x^3),\quad
 g(s)=\int_0^1\frac{u}{(1+su)^2}\dif u
 =\frac{\log(1+s)-s/(1+s)}{s^2}.
\end{equation}
Indeed $u^d\ge u$ and $(1+su)^{-1-d}\ge(1+su)^{-2}$.

For the positive term use symmetry and bound the integral over a union by the sum over its three copies. With $w(s)=(s-1)_+^2$ this gives
\[
 W'\le\int_S U\{w(sU)+w(sU+1)+w(|sU-1|)\}\dif s
 =\int_S U\sum_{i=0}^2(sU-i)_+^2\dif s.
\]
For each $s$ the last integrand increases in $U$, with variation at most $3s^2$. The comparison law is stochastically dominated by uniform measure because $d<1$. Therefore
\begin{equation}\label{tail}
 \E W'\le\int_S T(s)\dif s+O\left(x^{-3}\int_S s^2\dif s\right),
 \quad T(s)=\int_0^1 u\sum_{i=0}^2(su-i)_+^2\dif u .
\end{equation}

Expanding $\I_G e^{\theta\ell}P'$ and using $1\le e^{\theta\ell}\le1.1$ gives
\[
 \E[\I_G e^{\theta\ell}P']
 \le 1+\E(e^{\theta\ell}-1)-(1-c)\PP_d(G^c\mid\text{past})
       -c\E G_0(U)+1.1b\E W'.
\]
Subtracting $P$ adds $cF-bW$. In particular the remaining credit for current failure is only $(1-2c)F$. To keep enough precision, retain the dependence of overlap on the distance between two points. Put
\[
 K(v)=\frac{(0.9+0.1v)(2\I_{\{v\ge1\}}+2\I_{\{v\ge2\}})}{v^2}
 \quad(v>0),\qquad K(0)=0.
\]
The comparison density for the bracket above is bounded by $(d/x)K(r/x)$ since $v^{1-d}\le 1+0.1(v-1)$ for $v\ge1$. By symmetry and Fubini,
\[
 \int_0^\infty q(r)K(r/x)\dif r
 =x^2\int_{S^2}\{K(s+t)+K(|s-t|)\}\dif s\dif t.
\]
Indeed, integrate over ordered points in $A$ with positive difference. Opposite signs give the sum, and the two same-sign halves together give the absolute difference. Since $V=2xm$ and $0.910<d<0.911$, this yields
\begin{equation}\label{paircost}
 \E(e^{\theta\ell}-1)\le
 \frac{0.04555}{2m}\int_{S^2}\{K(s+t)+K(|s-t|)\}\dif s\dif t
 +O_\delta(m/x^2).
\end{equation}
Define the lower bound for available credit
\[
 r(s)=0.182\,\I_{\{s\ge1\}}s^{-2}+0.331\,g(s)
       +0.035\{w(s)-1.1T(s)\}.
\]
Indeed $(1-2c)d>0.182$, $s^{-1-d}\ge s^{-2}$ for $s\ge1$, and $cd^2>0.331$. Endpoints are immaterial in these integrals. The scalar estimate in Section~\ref{cert} is
\begin{equation}\label{scalar}
 r(s)+r(t)\ge 0.04555\{K(s+t)+K(|s-t|)\}
            +0.001+0.0001(s^2+t^2)\quad(s,t>0).
\end{equation}
Integrating over $S^2$ and dividing by $2m$ bounds the right side of \eqref{paircost} by $\int_S r(s)\dif s-0.0005m-0.0001\int_S s^2\dif s+O_\delta(m/x^2)$. Consequently
\[
 \E[\I_G e^{\theta\ell}P']-P
 \le -0.0005m-0.0001\int_S s^2\dif s
       +O_\delta\left(m/x^2+x^{-3}\int_S s^2\dif s\right).
\]
This proves the first assertion for sufficiently large $x$. The second follows from \eqref{excess}.
\end{proof}

\section{A rational certificate for the scalar estimate}\label{cert}
All decimals in the inequalities are exact. Here are details to reproduce \eqref{scalar} independently of the accompanying standard-library script \texttt{verify.py}. Write $r_0(s)=r(s)-0.0001s^2$. Direct integration gives
\[
 s^2T(s)=\sum_{i=0}^2\left((s-i)_+^4/4+i(s-i)_+^3/3\right).
\]
Hence $P_0(s)=s^2(w(s)-1.1T(s))$ is given on the three consecutive ranges by
\[
\begin{array}{ll}
 (0,1)&-11s^4/40,\\
 {[1,2)}&9s^4/20-19s^3/15+9s^2/20+11/120,\\
 {[2,\infty)}&7s^4/40+s^3/5-7s^2/4+187/120 .
\end{array}
\]
Put $Q(s)=0.035P_0(s)-0.0001s^4$. For $s\ge6$ the coefficients of $Q(6+u)-0.14(6+u)^2$ are nonnegative, giving $r_0(s)\ge0.14$ there.

Partition $[0,6)$ into 120 half-open cells $[l,h')$ of length $1/20$, indexed from zero. On each cell use the following lower bounds for the three terms of $r_0$.
\begin{enumerate}
\item Use $0.182/(h')^2$ if $l\ge1$, otherwise zero.
\item Use $0.331g(h')$, since $g$ decreases. For $\log v$ use the lower sum $2\sum_{j=0}^{31}u^{2j+1}/(2j+1)$ with $u=(v-1)/(v+1)$. The error is at most $2u^{65}/(65(1-u^2))$ for $v\ge1$, which also verifies the bounds on $d$.
\item On the first cell use $-0.009725(h')^2$ for $Q(s)/s^2$. Else set
\[
 B=\min_{0\le i\le4}
 \frac{[u^i](1+u)^4 Q((l+h'u)/(1+u))}{\binom4i}.
\]
Here $[u^i]$ extracts a coefficient. Substitution with $u\ge0$ proves $Q(s)\ge B$. Use $B/l^2$ if $B<0$ and $B/(h')^2$ otherwise.
\end{enumerate}
Round the sum down to six decimal places. Its minimum exceeds $0.053$. Thus pairs with a coordinate at least 6 satisfy \eqref{scalar} since $K\le2$. For the other pairs use the full ranges of the sum and absolute difference of the two cells. On any range $[u,v]$ an upper bound on $K$ is
\[
 \sum_{\substack{i=1,2\\v\ge i}}
 (1.8+0.2\max(u,i))/\max(u,i)^2.
\]
Subtract $0.04555$ times the two upper bounds from the sum of the two rounded lower bounds. The minimum over the 7260 unordered pairs with repetition is $19917821/3481000000>0.001$, attained at cells 19 and 40. This proves \eqref{scalar}.

\section{From selection times to a deterministic cutoff}\label{iteration}
Choose a fixed initial log height $x_0$ sufficiently large for Lemma~\ref{drift}. Expose all primes through $x_0$, then continue indefinitely by selected primes. Index these successive states by $j\ge0$, with $j=0$ the initial segment. Let $T_j$ include the initial losses, $J_j$ denote survival, and $B_j=\I_{J_j}e^{\theta T_j}$. Use $P_j,m_j$ for the current potential and scaled half-volume. On failed histories set the weighted process to zero. Since $P_j\ge0.6$, telescoping the drift over deterministic numbers of selections gives
\[
 0.0004\sum_{j\ge0}\E_d[B_jm_j]\le\E_d[B_0P_0]<\infty .
\]
Here $P_0$ denotes the initial potential, distinct from the polynomial of Section~\ref{cert}. The initial bound follows from finiteness of the primes involved. The second assertion of Lemma~\ref{drift} now gives
\[
 \E_d\sup_{j\ge0}B_j
 \le\E_d B_0+\sum_{j\ge0}\E_d[B_j(e^{\theta\ell_{j+1}}-1)]<\infty .
\]
In fact the summands dominate positive increments even if the next selection kills survival. Every deterministic cutoff above the initial height coincides with one of these states. Below it there are finitely many possible supports. This proves Theorem~\ref{moment} without stopping at the last selection before a cutoff.

\paragraph{Entropy interpretation.}
Let $\nu$ be any law on surviving supports up to $X$. Jensen's inequality applied to the likelihood ratio gives uniformly
\[
 D_{\rm KL}(\nu\Vert\PP_d)\ge \theta\,\E_\nu T_X-O_\delta(1).
\]
In particular, on supports with product at most $X$, $V_X\le2(h+\log X)$, so for $L=\log\log X$ we have
\[
 D_{\rm KL}(\nu\Vert\PP_d)
 \ge \theta(a\E_\nu K_X-L)-O_\delta(1).
\]
The coefficient exceeds the change-of-measure threshold $t_*$. The estimate concerns the entropy cost of the entire law, without imposing uniform failure at each record.

\section{The arithmetic exponent}\label{direct}
\paragraph{Upper bound.}
Recall $B(X)\le W(X)$ from Section~\ref{bern}. Under $\PP_d$ a particular squarefree support with product $r$ has mass $C_X(d)d^{K_X}/\varphi(r)$, where

\[
 C_X(d)=\prod_{p\le X}(1+d/(p-1))^{-1}\asymp(\log X)^{-d}.
\]
Using $d\,3^{t_*}=1$, $T_X\ge0$ and the volume bound for $r\le X$ gives
\[
 C_X(d) W(X)\le(1+\log X/h)^{t_*}\E_d[\I_{I_X}e^{t_*T_X}]
 \ll_\delta(\log X)^{t_*}.
\]

The upper count bound of Section~\ref{bern} now gives
\[
 A(X;\delta)\ll\frac X{\log X}B(X)
 \ll_\delta X(\log X)^{d+t_*-1}=X(\log X)^{-\beta}.
\]

\paragraph{Erasing and restoring a prime.}
Fix $0<z<b<d$ and $L=\log\log X$. Write $V_j=\exp(e^j)$, fix a large integer $M$, and select only the primes in $(V_M,Y]$ where $Y=X^{1/L^2}$. The following estimate also holds for arbitrary $Y>V_M$ and odds $z/p$ in place of $z/(p-1)$.

For an exact selected set $S$, write $N_j(S)=|S\cap (V_M,V_j]|$ for $j>M$. Let $\mathcal G$ require $N_j(S)\le bj$ for every such integer $j$. For any $z<b_0<b$, \eqref{pnt} gives $\E N_j\le z(j-M)+O_z(1)\le b_0j$ uniformly once $M$ is sufficiently large, including $j=M+1$. The upper cutoff can only reduce the mean. For small fixed $\lambda>0$, $\lambda b-(e^\lambda-1)b_0>0$. Independence and the exponential Markov inequality therefore give $\PP_z(\mathcal G^c)\ll\sum_{j>M}e^{-c'j}$ with $c'>0$.

For a failure on $\mathcal G$ choose a witnessing signed sum and erase its largest participating prime $p\in(V_{j-1},V_j]$. Other selected primes may be larger. Write $S'=S\setminus\{p\}$. Then $S'\in\mathcal G$. For every fixed $S'$ the unconditional masses satisfy
\[
 \PP_z(S'\cup\{p\})=\PP_z(S')\,z/(p-1)\quad(p\notin S')
\]
for the first odds law, with $z/p$ for the second. We make no independence assumption conditional on $\mathcal G$. In summing over restorations we drop the condition $S'\cup\{p\}\in\mathcal G$ and retain only $S'\in\mathcal G$. There are at most $2\cdot3^{bj}$ sign assignments on eligible remaining primes and the erased prime. Each restricts $\log p$ to a set
\[
 [t-\delta,t+\delta]\cap(e^{j-1},e^j]\cap(-\infty,\log Y]
\]
for a center determined by the signs and $S'$. Its total odds are $O_{\delta,z}(e^{-j})$ by \eqref{pnt}, since its length is at most $2\delta$ and its left endpoint is at least $e^{j-1}$. Summing first over possible restorations and then over $S'$ of total mass at most one shows that
\begin{equation}\label{erase}
 \PP_z(\text{failure})\ll_{\delta,z,b}
 \sum_{j>M}\big(e^{-c'j}+3^{bj}e^{-j}\big)=o_{M\to\infty}(1).
\end{equation}

\paragraph{Lower bound.}
Return to odds $z/(p-1)$ and $Y=X^{1/L^2}$. Choose $M$ so the failure probability is below $1/4$. The count has mean $z(L-2\log L)+O_{M,z}(1)$ and variance $O_z(L)$, so Chebyshev's inequality gives $|k-zL|\le L^{2/3}$ with probability tending to one. The intersection with survival has mass at least $1/2$ for large $X$.

Each resulting product $m$ satisfies $m\le Y^k=X^{o(1)}$. Its probability is $\exp(-zL+o(L))z^k/\varphi(m)$. Since $m/\varphi(m)\le k+1$ by ordering the primes, the sum of $1/m$ over these products is at least $\exp((z-z\log z)L+o(L))$. For each such $m$, every prime $X/(2m)<q\le X/m$ exceeds $e^\delta m$ for large $X$. Thus $mq$ is isolated and $q$ is recovered as its largest prime factor. The prime number theorem gives at least a constant times $X/(m\log X)$ choices. Letting $z\uparrow d$ proves the lower exponent $1-d+d\log d=\beta$.

This proves Theorem~\ref{headline}.

\section{Isolation at fixed density}\label{fixed}

We now allow $d$ to vary and reserve $\dc$ for the critical value. The subscripted weights $W_k$ use $1/p$ and a prime cutoff. They differ from the size-restricted weight $W(X)$ of Section~\ref{bern}. The parameters $L$ and the block lengths $l$ below are positive real numbers.

All logarithms are natural. Fix $U\ge2$ and $\delta>0$. Put $P=\exp(e^L)$ and $k=\lfloor dL\rfloor$. For a finite set $S$ of primes in $(U,P]$, let $\iso$ denote the property
\[
 \left|\sum_{p\in S}\epsilon_p\log p\right|\ge\delta
 \quad(\epsilon\in\{-1,0,1\}^S\setminus\{0\}).
\]
This is equivalent to separation by at least $\delta$ of the logarithms of all divisors of $\prod_{p\in S}p$. Define
\[
 W_k(L;\delta,U)=\sum_{|S|=k,\ S\in\iso}\prod_{p\in S}p^{-1},
 \qquad W_k^0(L;U)=\sum_{|S|=k}\prod_{p\in S}p^{-1}.
\]
Independent inclusion with probability $d/(p+d)$ gives conditional probability $W_k/W_k^0$ of isolation given $|S|=k$. Set
\[
 g(d)=d-d\log d,\qquad \dc=1/\log3,\qquad \dd=1/\log2.
\]

\begin{theorem}\label{main}
On $0<d<\dd$ both limits
\[
 H(d)=\lim_{L\to\infty} L^{-1}\log W_k,
 \qquad J(d)=\lim_{L\to\infty}-L^{-1}\log(W_k/W_k^0)=g(d)-H(d)
\]
exist and are independent of fixed $\delta,U$. The function $H$ is finite and concave. We have $J=0$ on $(0,\dc]$ and
\[
 J(\dc+\eta)=\kappa\eta+o(\eta)\quad(\eta\downarrow0),
 \qquad \log(11/10)\le\kappa<\infty.
\]
In particular $H'_-(\dc)-H'_+(\dc)=\kappa$.
\end{theorem}

A resonant support is a nonempty finite subset of the selected primes that violates $\iso$. Couple all upper cutoffs using the same inclusion indicators. The isolation events decrease as $P$ grows, so their probabilities have a limit.

\begin{theorem}\label{threshold}
In the independent inclusion model, the limiting probability of isolation as $P\to\infty$ tends to one as $U\to\infty$ if $0<d<\dc$. For $d>\dc$ it is zero for each fixed $U$. In the latter case there are almost surely infinitely many disjoint finite resonant supports.
\end{theorem}

For $d>\dd$, isolation is eventually impossible since $2^k$ separated subset sums must fit in $[0,ke^L]$. We leave the endpoint $d=\dd$ open.

\section{Prime weights and the subcritical estimate}\label{primeweights}

Write $M=\sum_{U<p\le P}1/p=L+O_U(1)$. Sample $k$ independent primes with probabilities $1/(Mp)$. The probability of distinct draws is $k!W_k^0/M^k$. This is bounded below for fixed $d$ and large $L$. Indeed requiring all draws above a large fixed cutoff costs a positive constant, and conditionally the union bound for repetitions is at most $\binom{k}{2}\sum_{p>U'}p^{-2}/(L+O_{U'}(1))^2<1/2$ for large fixed $U'$. Stirling gives
\[
 \log W_k^0=g(d)L+O_{d,U}(\log L).
\]

For independent inclusion with $d<\dc$, \eqref{erase} with odds $d/p$ proves the subcritical assertion of Theorem~\ref{threshold} by monotonicity in $U$. For the independent draws take $U=V_m$, $d<a_0<a<\dc$ and let $L$ tend to infinity for fixed large $m$. The expected number of draws through $V_j$ is at most
\[
 (k/M)(j-m+O(1))\le a_0j\qquad(j>m),
\]
since $k/M\to d$ and $m$ absorbs the absolute error. Apply the same exponential Markov bound with threshold $aj$. On the good event erase one participating index attaining the maximum, even in a tie. Sum over its $k$ possible positions and all remaining tuples satisfying the inherited count bounds. Restoring a specified value at this index costs $1/(Mp)$ under the unconditional product law. The clipped intervals used in \eqref{erase} still apply, and $k/M=O_d(1)$ for large $L$. This proves the same vanishing failure bound as $m\to\infty$ after $L\to\infty$.

Repeated draws themselves violate isolation. For any smaller fixed cutoff we may require all draws above $V_m$ at constant cost. This proves the limit defining $H(d)$ exists and equals $g(d)$ below $\dc$ and the first assertion of Theorem~\ref{threshold} (by monotonicity in $U$).

\section{A deterministic truncation and a transfer lemma}
An isolated set with $s$ log primes at most $t$ satisfies
\begin{equation}\label{binary}
 (2^s-1)\delta\le st.
\end{equation}
Indeed, use the $2^s$ distinct subset sums. In particular removing all log primes at most $t_0=L^4$ deletes only $O_\delta(\log L)$ entries. This avoids any estimate of a factorial tail.

We give the transfer in a form that permits different source and target tolerances. Write $l$ for a large source length and $k=\lfloor dl\rfloor$. Put $t_0=l^4$. The reciprocal mass $m_0$ up to log height $t_0$ is $O(\log l)$. By heredity and \eqref{binary},
\[
 W_k(l;\delta,U)\le
 \sum_{s=0}^{O_\delta(\log l)}
 \frac{m_0^s}{s!} W_{k-s}(l;\delta,e^{t_0}).
\]
Thus some $k'=k-O_\delta(\log l)$ retains weight at least $e^{-m_0}W_k$.

Partition log heights starting at $t_0$ into full bins of width $\Delta=\delta/(4k')$, extending the last bin past $e^l$ if necessary. Keep each increasing list of occupied bins of an isolated configuration exactly once. No two chosen entries can occupy one bin. Denote the reciprocal prime mass of a log bin $I$ by $w(I)$. For every scale $M\ge1$ and bin $I=[t,t+\Delta)$, \eqref{pnt} gives
\[
 w(MI)=\log(1+\Delta/t)+O((Mt)^{-2}),\qquad
 w(MI)/w(I)=1+O_{\delta,d}(l^{-3}).
\]
Here $1/(t\Delta)=O_{\delta,d}(l^{-3})$ uniformly, with $d$ fixed. The same estimate applies to the full final bin. Across $k'=O_d(l)$ bins the product of the weight ratios is $\exp(O_{\delta,d}(k'l^{-3}))=1+O_{\delta,d}(l^{-2})$.

In each list fix one witness. Every choice in the scaled bins differs in each log coordinate from the scaled witness by at most $M\Delta$. Hence every nonzero signed sum in that block has magnitude at least $3M\delta/4$. The different lists have disjoint images. The original weight is bounded above by the sum of products of full bin weights, and the scaled products count only admissible choices. Consequently we may use a block of $k'$ primes, with log heights in $[Mt_0,2Me^l]$, total log sum at most $2k'Me^l$ and weight at least
\begin{equation}\label{block}
 \exp(-O_{U,\delta,d}(\log l))W_k(l;\delta,U).
\end{equation}
If preceding blocks have total log sum $S$ and target tolerance $\delta'$, it suffices to take $M\ge1$ with $M\delta\ge4(S+\delta')$. For a combined signed sum use the last nonzero block. The prime ranges can be kept disjoint by the same choice for large $l$.

\section{Filling the exact count and proving a limit}
For clarity we give details of the available space. For any $0<b<\dd$, put $\alpha=e^{1/b}>2$ and choose $u>0$ with $(1+u)/(\alpha-1)<1$. Starting from total log sum $S$, use one prime from each of
\[
 [A\alpha^j,(1+u)A\alpha^j]\quad\text{in log coordinates},\quad 0\le j<r,
\]
where $A=C_b(S+\delta'+1)$ with $C_b$ sufficiently large. Each log prime exceeds the preceding sum by at least $\delta'$, and each window has weight bounded below by a positive constant by \eqref{pnt}. Take $A$ above the target cutoff and a fixed PNT threshold as needed. The final log height is at most $C(S+1)e^{r/b}$ and the weight cost at most $O(r)$ in the logarithm. Taking $d<b<\dd$ proves $\log W_k\ge-O_d(L)$ for all large $L$.

Fix a source block as in \eqref{block}, and a target pair $(\delta',U')$. Use copies with scales $M_1$ sufficiently large and
\[
 M_{j+1}=C_0(k'+1)e^l M_j,
 \qquad T=l+\log(C_0(k'+1)).
\]
Choose $C_0$ large depending on the tolerances. By the geometric sum bound the total log sum of the first $m$ blocks is at most $4k'M_m e^l\le C_1e^{mT}$. These scales satisfy the transfer condition for each block and $M_1$ may be fixed independently of the number of copies. Increase $C_0$ so $T>l$. The target cutoff is respected.

For arbitrary large target length $L$ choose
\[
 m=\left\lfloor\frac{(b-d)L-C_2}{bT-k'}\right\rfloor,
 \qquad r=\lfloor dL\rfloor-mk'.
\]
Since $k'/T<d<b$, we have $r\ge0$ for large $L$ and
$mT+r/b\le L-C_2/b$. A sufficiently large constant $C_2$ therefore leaves room for the $r$ extra primes. Use a common deterministic upper bound $C_1e^{mT}$ for $S$ in the filling windows. The ranges are disjoint, so weights multiply. For fixed $l$ as $L\to\infty$,
\[
 m/L\to(b-d)/(bT-k'),\qquad r/L\to b(dT-k')/(bT-k')=O_{d,b,\delta,\delta'}(\log l/l).
\]
The normalized log weights $l^{-1}\log W_k$ are bounded above by Section~\ref{primeweights} and below by the geometric construction above. Thus the factor $(b-d)l/(bT-k')=1+O(\log l/l)$ causes a vanishing error. Using \eqref{block}, then taking $l$ along a maximizing subsequence, yields
\[
 \liminf_{L\to\infty}\frac{\log W_{\lfloor dL\rfloor}(L;\delta',U')}{L}
 \ge \limsup_{l\to\infty}\frac{\log W_{\lfloor dl\rfloor}(l;\delta,U)}{l}.
\]
This proves existence and independence of both fixed parameters in one step.

For concavity take $d=(1-v)a+vb$ with $0<v<1$ and $a,b\in(0,\dd)$. Choose $d<c<\dd$. Use two source lengths $(1-v)(L-D)$ and $v(L-D)$ with $D=\sqrt L$. Transfer both as above, scaling the second using the deterministic upper bound for the first sum. The combined log sum is at most $\exp(L-D+O(\log L))$. The missing count is $dD+O(\log L)$, positive and fillable since $d/c<1$. Both losses are $o(L)$. Hence $H(d)\ge (1-v)H(a)+vH(b)$. Finiteness and concavity give continuity and $H(\dc)=g(\dc)$.

\section{The change of slope and the threshold}\label{slope}

Fix $0<d<\dd$ and $k=\lfloor dL\rfloor$. Apply Theorem~\ref{moment} at its single fixed intensity $\dc$, with upper cutoff $P$. Restrict to exact supports counted by $W_k(L;\delta,U)$, requiring all primes up to $U$ absent. Each has probability at least $C_P(\dc)\dc^k\prod_{p\in S}1/p$, and $V_P\le2h+2ke^L$ gives $T_P\ge k\log3-\log(1+ke^L/h)$. Consequently
\[
 1\gg_\delta C_P(\dc)\dc^k W_k
 \exp\{\theta(k\log3-\log(1+ke^L/h))\}.
\]
Taking normalized logarithms gives
\begin{align*}
 H(d)&\le\dc-d\log\dc-\theta(d\log3-1),\\
 J(d)&\ge\theta(d\log3-1)-[\dc-d+d\log(d/\dc)].
\end{align*}
The bracket is $O(\eta^2)$ at $d=\dc+\eta$. Concavity gives finite one-sided slopes at $\dc$, and $H'_-(\dc)=-\log\dc$. Thus
\[
 \kappa=J'_+(\dc)=H'_-(\dc)-H'_+(\dc)
 \ge \theta\log3=\log(11/10)>\log\log3 .
\]
This proves Theorem~\ref{main}. In particular $H'_+(\dc)<0$, so $\dc$ uniquely maximizes $H$.

\paragraph{Above the threshold.}
To finish Theorem~\ref{threshold}, first take a fixed $v>\dc$ sufficiently close to $\dc$ that $v<\dd$ and $J(v)>0$. For independent selection at odds $v/p$ above $U$, the count has mean $vL+O_{U,v}(1)$ and variance $O_{U,v}(L)$. For every sequence $k/L\to v$ the conditional probability of isolation is $\exp(-J(v)L+o(L))$ by the deletion argument in the first paragraph of Section~\ref{ordinary}, which uses only existence and continuity of $H$. This is uniform for $|k-vL|\le L^{2/3}$ by selecting a worst index at each $L$. Concentration thus gives vanishing survival. For arbitrary $d>\dc$ choose such a $v<d$ and couple the inclusion indicators by common uniform random variables. Isolation is decreasing, so survival also vanishes at $d$. For every integer lower cutoff the infinite tail almost surely contains a finite resonance. Intersect these countably many full-probability events and choose each new support above all previously used primes.

\section{Counting ordinary integers}\label{ordinary}

For fixed $\delta>0$ define
\[
 A_k(X;\delta)=\#\{n\le X:\ \omega(n)=k,\ 
 \log(v/u)\ge\delta\ \text{for all divisors }u<v\text{ of }n\}.
\]
Here $\omega$ counts distinct prime factors. Write $A(X;\delta)=\sum_k A_k(X;\delta)$ and $L=\log\log X$ throughout this section. We count the integer 1 by convention.

\begin{theorem}\label{arithmetic}
For any sequence $k/L\to d\in(0,\dd)$,
\[
 A_k(X;\delta)=X(\log X)^{H(d)-1+o(1)}.
\]
Without fixing the count,
\[
 A(X;\delta)=X(\log X)^{-\rho+o(1)},\qquad
 \rho=1-\sup_{0<d<\dd} H(d)
     =\inf_{0<d<\dd}\{1-g(d)+J(d)\}.
\]

Both estimates also hold when the count is restricted to squarefree integers, or to $X/2<n\le X$, or both. Here $\rho=1-g(\dc)=\beta$ and the supremum is attained only at $\dc$.

\end{theorem}

\begin{proof}

We first allow the count to vary.
For any $j\le k$, deleting $k-j$ primes preserves isolation. Ignoring the multiplicity of the resulting descriptions gives
\[
 W_k(L;\delta,2)\le W_j(L;\delta,2)\, M^{k-j}/(k-j)!,
 \qquad M=\sum_{2<p\le X}1/p=L+O(1).
\]
For $k/L\to d$ compare to $j=\lfloor(d-\epsilon)L\rfloor$ for an upper bound and apply the same inequality starting from $\lfloor(d+\epsilon)L\rfloor$ for a lower bound. After division of logarithms by $L$, the errors for fixed $\epsilon$ tend to $g(\epsilon)$ by Stirling. Continuity of $H$ and $g(0+)=0$ prove the moving-count assertion for the harmonic weights. Allowing 2 changes the upper estimate to $W_k+W_{k-1}/2$ by removing 2, and leaves the lower estimate valid. Write $W_j^+$ for weights allowing 2. Deletion works verbatim for these weights with $M^+=M+1/2$.

\paragraph{Summing the Bernoulli weights.}
Let $Q_j$ be the contribution to $\wh(X)$ from radicals with $j$ prime factors. Comparing the odds $1/(p-1)$ to $1/p$ gives
\[
 W_j^+\le Q_j\le(j+1)W_j^+.
\]
Indeed the $i$th smallest prime is at least $i+1$, so the correction factors telescope. By Proposition~\ref{compare} and the exact law of $R_X$,
\[
 A(X;\delta)/X\asymp_\delta C_X\sum_{j\ge0}Q_j,\qquad
 \log C_X=-L+O(1).
\]
Here the radicals may exceed $X$. By \eqref{binary}, $(2^j-1)\delta\le j\log X$ for $j>0$ with $Q_j>0$, so $j\le\dd L+O_\delta(\log L)$ (first obtain $j=O_\delta(L)$ by exponential growth). Thus the sum and its largest term have the same normalized logarithmic limit whenever either limit exists.

Choose maximizing indices along a subsequence realizing the upper limit and pass to a further subsequence with $j/L$ convergent. Interior densities give $H(d)$ by the moving-count argument. At zero, $W_j^+\le(M^+)^j/j!$ has log upper bound $o(L)$. At $\dd$, delete down to $\lfloor(\dd-\epsilon)L\rfloor$ to obtain a normalized log upper bound $\sup H+g(\epsilon)+o(1)$, and let $\epsilon\downarrow0$. Conversely every interior density supplies a lower bound. Hence $L^{-1}\log\wh(X)\to\sup H$ and $\rho=1-\sup H$. 

Section~\ref{slope} identifies this supremum as $g(\dc)$.

\paragraph{Individual counts and restrictions.}
Removing the full prime power as in Section~\ref{bern} leaves an isolated integer with $k-1$ distinct prime factors. Grouping by its radical gives
\[
 A_k(X;\delta)\ll\sqrt X+\frac X{\log X}Q_{k-1}
 \ll\sqrt X+\frac X{\log X} k W_{k-1}^+ .
\]
This proves the upper bound for interior densities.

\paragraph{Adding one dominant prime.}
Put $Y=X^{1/L^2}$. Take any isolated squarefree $m$ with $k-1$ prime factors in $(2,Y]$. Then $m\le X^{O(1/L)}$. For every prime $X/(2m)<q\le X/m$, we have $q>m e^\delta$ for large $X$. The two divisor sets of $mq$, namely the divisors of $m$ and their multiples by $q$, are separated by a log gap exceeding $\delta$. There is no duplication since $q$ is the largest prime factor. The prime number theorem uniformly gives $\gg X/(m\log X)$ choices. Consequently
\[
 A_k(X;\delta)\gg\frac{X}{\log X}W_{k-1}(L-2\log L;\delta,2).
\]
The moving-count result applies because $(k-1)/(L-2\log L)\to d$. This proves the first formula even with both restrictions.

Taking the supremum over interior densities in this lower bound gives the unrestricted exponent even for squarefree integers in the upper half interval. This finishes the proof.
\end{proof}

\paragraph{Conditional interpretation.}
The same deletion and dominant-prime bounds without isolation, using $W_k^0$ instead of $W_k$, give $X(\log X)^{g(d)-1+o(1)}$ integers with $k$ distinct prime factors. Thus for an ordinary uniform integer conditioned on $\omega(n)=k$ the isolation probability is $(\log X)^{-J(d)+o(1)}$. This conclusion retains the derivative jump of Theorem~\ref{main}.

\section{A density plateau under conditioning}\label{plateau}

What changes when the supply of primes increases past the critical density? We vary the inclusion odds by a factor $z>0$. The change of slope in Theorem~\ref{main} gives an interval on which the density of surviving sets stays fixed. We also describe the distribution of primes inside a typical window of logarithmic scale.

In this section $a$ is an offset in the odds and $\PP_z$ refers to the specified offset. For all primes $p\le X$ use independent indicators with
\[
 \PP_z(\xi_p=1)=\frac{z}{p-a+z},\qquad a\in\{0,1\}\ \text{fixed}.
\]
The case $a=0$ gives reciprocal-product weights, now including 2. At $a=1,z=1$ this is precisely Section~\ref{bern}. Write $K=\sum_{p\le X}\xi_p$, $L=\log\log X$, and $I_X$ for isolation of the selected product. Set
\[
 z_+=\dc e^\kappa,\qquad
 F(z)=\sup_{0<d<\dd}\{H(d)+d\log z\},\qquad
 D(z)=z-\dc-\dc\log(z/\dc).
\]

\begin{theorem}\label{plateauthm}
For either choice of $a$ and each fixed $z>0$ the limit
\[
 R(z)=\lim_{X\to\infty}-L^{-1}\log\PP_z(I_X)=z-F(z)
\]
exists. We have $z_+\ge 1.1/\log3>1$. The rate is zero for $0<z\le\dc$. The exact range of equality $R(z)=D(z)$ is $\dc\le z\le z_+$. In particular,
\begin{equation}\label{quad}
 R(\dc+\varepsilon)=\frac{\varepsilon^2}{2\dc}+O(\varepsilon^3)
 \qquad(\varepsilon\downarrow0).
\end{equation}
For each fixed $\dc\le z<z_+$ and $\eta>0$ there is $c>0$ such that for all large $X$,
\begin{equation}\label{plateaucon}
 \PP_z\bigl(|K/L-\dc|\ge\eta\mid I_X\bigr)\le e^{-cL}.
\end{equation}
At $z=z_+$, \eqref{plateaucon} holds for every $\eta>0$ exactly when $H$ has no nontrivial affine interval starting at $\dc$ to the right with slope $H'_+(\dc)$. For $z>z_+$ there exist $\eta,c>0$ such that $\PP_z(K/L\le\dc+\eta\mid I_X)\le e^{-cL}$ for all large $X$.
\end{theorem}

\begin{proof}
Let $Q_{a,j}$ be the sum of $\prod_{p\in S}(p-a)^{-1}$ over isolated $j$-element supports. Thus $Q_{0,j}=W_j^+$ and $Q_{1,j}=Q_j$. The exact probability is
\[
 \PP_z(I_X)=\frac{Z_X(z)}{\prod_{p\le X}(1+z/(p-a))},
 \qquad Z_X(z)=\sum_j z^j Q_{a,j}.
\]
The denominator has logarithm $zL+O_z(1)$ by \eqref{pnt} and summability of $p^{-2}$. The largest-term argument in Section~\ref{ordinary} applies with the additional term $(j/L)\log z$. At the upper endpoint, deletion to density $\dd-\epsilon$ costs at most $g(\epsilon)+\epsilon|\log z|+o(1)$ on the normalized log scale. At zero the upper bound is zero, approached from inside since $H=g$ near zero. Hence $L^{-1}\log Z_X(z)\to F(z)$.

The asserted lower bound on $z_+$ follows from Section~\ref{slope}. Put $\Phi_z(d)=H(d)+d\log z$. For $z\le\dc$, the upper bound $g(d)+d\log z$ has unique maximum $z$ at $d=z$, where $H=g$. At the critical density the one-sided slopes are
\[
 \Phi'_{z,-}(\dc)=\log(z/\dc),\qquad
 \Phi'_{z,+}(\dc)=\log(z/z_+).
\]
Concavity makes $\dc$ a maximizer exactly on the stated closed interval. Substituting $H(\dc)=g(\dc)$ gives $R(z)=D(z)$ there and strict inequality $R(z)<D(z)$ elsewhere. Taylor expansion gives \eqref{quad}.

For $\dc<z<z_+$ the two supporting lines give
\[
 \Phi_z(\dc)-\Phi_z(d)\ge
 \min\{\log(z/\dc),\log(z_+/z)\}\,|d-\dc|.
\]
At $z=\dc$ strict concavity of the upper bound $g(d)+d\log\dc$ supplies a positive gap outside each fixed neighborhood. At $z_+$ the left slope is positive and the right slope is zero. A second maximizer on the right would force precisely the stated affine interval. In its absence, concavity gives a positive gap beyond any fixed distance on either side. Each such gap gives \eqref{plateaucon} by applying the same largest-term argument to the restricted sum, using deletion at the upper endpoint with arbitrarily small $\epsilon$. Conversely an interior second maximizer $d$ contributes $\exp(o(L))$ conditional probability at $j=\lfloor dL\rfloor$, precluding exponential concentration. For $z>z_+$ the positive right slope gives a point to the right of $\dc$ with value strictly above the supremum on $d\le\dc+\eta$ for some $\eta>0$. The restricted sum gives the last assertion.
\end{proof}

\paragraph{The arithmetic point is interior.}
For $a=1$, Proposition~\ref{compare} gives $R(1)=\rho$. The strict inequality $z_+>1$ places $z=1$ inside the plateau, where $D(1)=\beta$. In particular, if $n$ is sampled uniformly from isolated integers up to $X$, then for each $\eta>0$ and some $c_\eta>0$,
\[
 \PP\big(|\omega(n)/L-\dc|\ge\eta\big)\le e^{-c_\eta L}
\]
for sufficiently large $X$. Indeed the bound for $A_k$ in Section~\ref{ordinary} costs only a shift by one and a factor $O(X/\log X)$ on $Q_{k-1}$. Summing outside the indicated range of concentration costs an exponentially small fraction of $\sum_j Q_j$ by \eqref{plateaucon} with tolerance $\eta/2$. The total error $O_\delta(L\sqrt X)$ is negligible by Theorem~\ref{headline}.

\subsection{The profile across prime scales}
Write $\nu_X=\PP_z(\,\cdot\mid I_X)$ and $\pi_X=\PP_{\dc}$ with the same $a$. The next statement specifies a sense in which survivors resemble independent critical selections. Let
\[
 K_X(s)=\sum_{p\le\exp(e^{sL})}\xi_p,\qquad 0\le s\le1.
\]
For $0\le j< m=\lfloor L\rfloor$ let $B_j$ consist of primes with $j<\log\log p\le j+1$. Subscripts on measures denote restriction to the indicated coordinates.

\begin{prop}\label{profile}
Fix $\dc\le z<z_+$. For every $\eta>0$ and some $c>0$,
\[
 \nu_X\left(\sup_{0\le s\le1}|K_X(s)/L-\dc s|>\eta\right)
 \le e^{-cL}
\]
for all sufficiently large $X$. Moreover,
\[
 \frac1m\sum_{j=0}^{m-1}
 \|(\nu_X)_{B_j}-(\pi_X)_{B_j}\|_{\rm TV}^2\longrightarrow0.
\]
In particular the number of selected primes in a uniformly and independently chosen window $B_j$ converges in law to $\mathrm{Pois}(\dc)$.
\end{prop}

\begin{proof}
On isolated configurations the log likelihood ratio is
\begin{align*}
 \log\frac{d\nu_X}{d\pi_X}
 &=K\log(z/\dc)+\sum_{p\le X}\log\frac{p-a+\dc}{p-a+z}
       -\log\PP_z(I_X)\\
 &=(K-\dc L)\log(z/\dc)+o(L).
\end{align*}
The remainder is deterministic and uses $R(z)=D(z)$. Any event with $\pi_X$-probability at most $e^{-bL}$ therefore has exponentially small $\nu_X$-probability. At $z=\dc$ this follows immediately from the deterministic $o(L)$ bound. For $z>\dc$ restrict first to $|K-\dc L|\le uL$ with $u|\log(z/\dc)|<b/2$, and use \eqref{plateaucon} on the complement. Under $\pi_X$, the mean of $K_X(s)$ is $\dc sL+O(1)$ uniformly by \eqref{pnt}. Exponential Markov bounds for independent indicators give exponential concentration at a fixed finite grid of mesh less than $\eta/(4\dc)$ with tolerance $\eta L/2$. Monotonicity interpolates between grid points. The transfer just proved gives the first assertion.

On survival $K=O_\delta(L)$ by \eqref{binary}. Taking expectations of the likelihood identity and using \eqref{plateaucon} gives relative entropy
$D_{\rm KL}(\nu_X\Vert\pi_X)=o(L)$. Since $\pi_X$ is a product law, the entropy chain rule and convexity give
\[
 2\sum_{j<m}\|(\nu_X)_{B_j}-(\pi_X)_{B_j}\|_{\rm TV}^2
 \le\sum_{j<m}D_{\rm KL}((\nu_X)_{B_j}\Vert(\pi_X)_{B_j})
 \le D_{\rm KL}(\nu_X\Vert\pi_X),
\]
where the first inequality is Pinsker's with total variation defined as the supremum over events. Finally the sum of critical inclusion probabilities on $B_j$ tends to $\dc$ and their maximum tends to zero as $j\to\infty$. The product of their Bernoulli generating functions thus tends to $\exp(\dc(u-1))$ for $0\le u\le1$. Averaging over windows and using Cauchy--Schwarz proves the Poisson limit.
\end{proof}

The profile concerns a typical window. Full independence on all primes would be a stronger assertion. For example, a fixed finite resonant support is forbidden under $\nu_X$ yet has positive inclusion probability under $\pi_X$.

\paragraph{Scope.}
The cost at fixed count grows linearly to first order above $\dc$, whereas the rate for random counts grows quadratically by \eqref{quad}. The bounds here leave the exact right endpoint $z_+$ and the finer order of $A(X;\delta)$ beyond the logarithmic exponent undetermined.

\end{document}